\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{xcolor,tikz}
\definecolor{ink}{HTML}{16476B}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\newcommand{\PaperTitle}{Algebraic independence of Champernowne constants over fields of digit and Mahler values}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={YURI ODAGIRI},pdfsubject={Preprint}}
\title{\bfseries \PaperTitle}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace 31 December 2026}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\allowdisplaybreaks[1]
\newcommand{\DD}{\mathcal D}
\newcommand{\MM}{\mathcal M}
\newcommand{\CC}{\mathcal C}
\newcommand{\PP}{\mathcal P}
\newcommand{\NN}{\mathcal N}
\newcommand{\FF}{\mathcal F}
\newcommand{\RR}{\mathbb R}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\NNat}{\mathbb N}
\newcommand{\Cplx}{\mathbb C}
\newcommand{\ST}{\mathrm{ST}}
\newcommand{\vect}[1]{\mathbf{#1}}
\newcommand{\ac}[1]{\overline{#1}}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\ind}{\mathbf 1}

\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
Are the numbers obtained by concatenating the positive integers in different
bases algebraically independent, even when the bases are powers of one another?
We prove joint independence in all integer bases over the compositum of two
fields, generated respectively by digit series of linear factor complexity at
algebraic arguments and by finite one-variable Mahler values. We include
all moments indexed by nonnegative integer powers and a continuum of
normal numbers in each base. Masks list equal-length integers in
ascending or descending order, keeping each intact. With all moments
present, our lower bound for polynomial evaluations with moving coefficients
holds exactly when each finite set of mask labels at each base admits
a width for which every sufficiently late window has full column rank,
including the column of ones.
The proof combines an estimate independent of the number of unit shifts
with a second variable that separates poles at equal exponential rates. We also prove descent for Mahler's \(U\)-numbers and two
bounds for finite digit prefixes. A projective Subspace Theorem for curve
periods allows us to adjoin that field of coefficients.
\end{abstract}

\section{The constants and the main results}\label{sec:intro}

Write \(k=\ac{\QQ}\subset\Cplx\). For an integer \(b\ge2\), let
\(\ell_b(m)\) denote the number of digits of the positive integer \(m\) in
base \(b\). Put
\[
 D_b(m)=\sum_{a=1}^m\ell_b(a),\qquad
 C_{b,r}=\sum_{m\ge1}m^r b^{-D_b(m)}\quad(r=0,1,\ldots),\qquad C_b=C_{b,1}.
\]
The series converge absolutely. The base-\(b\) expansion of \(C_b\) after
the radix point lists \(1,2,3,\ldots\) without leading zeros. In the
moment \(C_{b,r}\), the position \(D_b(m)\) depends on \(m\) alone,
even when the weight is \(m^r\). The question of joint independence arises already
for \(C_2,C_4\). Blocks of length \(2j\) in base two and length \(j\) in
base four end at the same integer \(4^j-1\), and a comparison of exponential
orders alone can leave the two contributions tied.

For a finite or infinite word \(w\), let \(p_w(n)\) count its distinct
contiguous factors of length \(n\), counting only factors contained in
the word. Use zero-based positions and half-open intervals. Let \(\DD\)
be the field over \(k\) generated by
\[
 \sum_{i\ge0}a_i\alpha^i,\qquad
 \alpha\in k,\quad 0<|\alpha|<1,\quad
 a=(a_i)_{i\ge0}\text{ on a finite alphabet in } k,\quad p_a(n)=O(n).
\]
Let \(\MM\) be the field over \(k\) generated by finite values of scalar
Mahler functions with algebraic Taylor coefficients at algebraic arguments
in the open unit disc. Section~\ref{sec:mahler} specifies the equation
and allows singularities at intermediate iterates. We write products of
subfields of \(\Cplx\) for their composita.

A binary sequence \(\sigma\) prescribes an ordering. List all \(j\)-digit
integers in increasing order when \(\sigma(j)=0\) and in decreasing order
when \(\sigma(j)=1\), retaining the order of digits inside each integer.
Concatenate these lists for \(j=1,2,\ldots\) after the radix point and
call the resulting real number \(C_b(\sigma)\). The entry at zero is unused.
For a binary sequence \(x\) and \(l\ge1\), let \(e_l(x)\) be the integer
with binary expansion \(1x[0,l)\). Set
\[
 \epsilon_x(j)=\ind_{\{v_2(j)\in\{e_l(x):l\ge1\}\}},
 \qquad C_b[x]=C_b(\epsilon_x).
\]
Here \(v_2(j)\) is the exponent of two in \(j\). Let \(\CC\) be the
field over \(k\) generated by the indexed family
\[
 \vect C_*=(C_{b,r})_{b\ge2,\ r\ge0}\ \sqcup\ (C_b[x])_{b\ge2,\ x\in\{0,1\}^{\NNat}},
\]
where the labels are the disjoint union of the pairs \((b,r)\) and
\((b,x)\). Each pair occurs once.

\begin{mainthm}\label{thm:A}
The family \(\vect C_*\) is algebraically independent over \(\DD\MM\).
More generally, if \(\Omega\supseteq k\) satisfies \(\ST_0(\Omega)\)
of Section~\ref{sec:scales}, then \(\vect C_*\) is algebraically
independent over \(\Omega\DD\MM\), and \(\Omega\) and \(\DD\MM\CC\)
are linearly disjoint over \(k\). For every fixed \(b\), the numbers
\(C_b[x]\) are normal in base \(b\) and form a set of cardinality continuum.
\end{mainthm}

In particular \(\pi,C_2,C_4,C_{10}\) are algebraically independent even
over \(\DD\MM\). For this statement we use the field \(\PP\) of curve
periods in \cite{OAI} and the projective theorem there, as specialized
in \cite{O}. The generators of \(\DD\MM\) can have relations among
themselves. The Thue--Morse example in Section~\ref{sec:descent} lies
in both fields.

To see the role of the coding, take any finite list of distinct \(x_i\)
at one base. All their masks vanish at every odd length. To isolate \(x_i\),
choose a prefix unique to it in the list, put \(e=e_l(x_i)\), and
take \(j\equiv2^e\pmod {2^{e+1}}\). The initial one in the code records
the length, so exactly the \(i\)-th mask is one. Each of these patterns
occurs with bounded gaps. For general masks we shall need just the following
condition, denoted by \(\mathrm{WR}\). At each base and for every finite
selection of distinct mask labels, some \(L\) makes the rows
\[
            (1,\sigma_1(j),\ldots,\sigma_h(j))
\]
span \(\QQ^{h+1}\) on every sufficiently late interval of \(L\) consecutive
lengths. The value of \(L\) may depend on the selection. Theorem~\ref{thm:E} shows that \(\mathrm{WR}\) is equivalent to the
bound in Theorem~\ref{thm:D}. We do not claim that algebraic independence
alone implies \(\mathrm{WR}\).

We give two further consequences. In both, \(\Omega\) satisfies
\(\ST_0(\Omega)\), and \(k\subseteq B_0\subseteq B\), where the comparison
field \(B\) of Section~\ref{sec:scales} contains \(\DD\MM\).
Bars on fields mean algebraic closure inside \(\Cplx\). For a nonzero
integer polynomial \(P\), let \(H(P)\) be the maximum absolute value of
its coefficients. For \(x\in\Cplx\) let \(w_d(x)\) be the supremum of
the real \(w\) for which
\[
   0<|P(x)|\le H(P)^{-w},\qquad \deg P\le d
\]
holds for arbitrarily large heights. A transcendental \(x\) is a
\(U\)-number if some \(w_d(x)\) is infinite.

\begin{mainthm}\label{thm:B}
If \(x\in\ac{\Omega B_0\CC}\setminus\ac{B_0}\), then \(w_d(x)<\infty\)
for every fixed \(d\ge1\). Thus every \(U\)-number in
\(\ac{\Omega B_0\CC}\) already lies in \(\ac{B_0}\).
\end{mainthm}

The bound may depend on the degree. Under the full Subspace Theorem
hypothesis of Section~\ref{sec:old}, we have \(w_d(x)=d\) for real
\(x\in\Omega B'\setminus B'\), where \(B'=B\CC\). Taking
\(\Omega=\PP\) gives \(w_d(\pi+C_b)=d\).

\begin{mainthm}\label{thm:C}
Let \(x\in\RR\cap(\ac{\Omega B_0\CC}\setminus\ac{B_0})\). In any
integer radix at least two let \(w\) be the digit word of the fractional
part of \(x\), using the terminating expansion when there is a choice.
Fix a real \(c\ge1\).
\begin{enumerate}
\item There is an integer \(L\ge1\) such that
\(p_{w[0,Ln)}(n)>cn\) for all sufficiently large \(n\).
\item Among words \(v\) of length \(M\) on the same alphabet satisfying
\(p_v(j)\le cj\) for \(1\le j\le M\), the minimum Hamming distance from
\(w[0,M)\), divided by \(\log M\), tends to infinity.
\end{enumerate}
\end{mainthm}

Examples are \(C_2\) in base ten and \(\sqrt{\pi+C_{10}}\) in base two.
These conclusions concern prefix complexity. In particular, they do
not establish normality of \(C_2\) in base ten.

\paragraph{Background and approach.}
Mahler proved the transcendence of each individual \(C_b\)
\cite[Satz~2]{Ma}. The exclusion of \(U\)-numbers for a single \(C_b\)
is also known \cite[Théorème~5.1]{AB2}.
Our conclusions concern simultaneous relations across bases and descent
to a prescribed comparison field. Chen's method \cite[Sections~4.1--4.3]{Ch}
gives an estimate uniform in the number of unit shifts and a way of
comparing formal series with numerical approximations. Joint multiplicative
independence of the arguments in \cite[Theorem~3]{Ch} excludes
\(1/2,1/4\). The linear complexity hypothesis there also differs from
the normal expansions considered here. We keep all multiplicative
relations among the shifts. The new step is to vary the block scales in a second variable
and detect the first possible pole in a putative relation.
The shift at that pole can have exactly the same exponential weight as
one from another base.

For real irrational numbers algebraic over \(\PP\), both digit bounds
in Theorem~\ref{thm:C} are already known \cite[Corollary~4]{TH}.
The common lengths in \cite[Theorem~3]{TH} motivate our use of a
common sequence of scales. Here we can adjoin the comparison field
\(B_0\) and the concatenations before taking the algebraic closure,
provided the number in question is transcendental over \(B_0\).
We include Mahler values in \(B\) by adapting the
method of \cite{Wa,Lo} at singular arguments. Long's theorem
\cite[Theorem~1]{Lo} separates a field of \(E\)-values and a field of
Mahler values. Our use of the latter field is on the coefficient side
of an independence assertion about concatenations.

Theorem~\ref{thm:D} gives the moving lower bound behind
Theorems~\ref{thm:A}--\ref{thm:C}. The normalization is imposed
after combining the coefficients. If the bound failed, the argument
of Section~\ref{sec:transfer} would use the estimate of
Section~\ref{sec:bound} to produce a nontrivial formal relation. The poles in Section~\ref{sec:block}
rule out such a relation even when two bases give equal rates.

\section{Common scales and varying coefficients}\label{sec:scales}

Use absolute values extending those of \(\QQ\), local weights
\(d_v=[K_v:\QQ_v]/[K:\QQ]\) on a number field \(K\subset\Cplx\), and
absolute logarithmic heights \(h\). Thus for a nonzero vector \(z\),
\(h([z])=\sum_v d_v\log\|z\|_v\), with the maximum norm.
Let \(v_0\) correspond to the given inclusion, and put \(\delta=d_{v_0}\).

We use the classical number-field Subspace Theorem in the normalization
of \cite[Section~1.1]{ST}. For a formulation allowing algebraic
coefficients, see Theorem~E of the preprint version of \cite{AB},
which uses Euclidean norms at the infinite places. For fields \(\Omega\) containing \(k\) write
\(\ST_0(\Omega)\) for the following assertion for every \(K\), every
finite set \(S\) of places containing all infinite places, and \(m\ge2\).
At \(v_0\) take the rows of any fixed invertible \(m\times m\) matrix
over \(\Omega\), evaluating by the specified inclusion and the usual
complex modulus. Take the coordinate forms elsewhere in \(S\).
For every \(\eta>0\), the nonzero \(z\in K^m\) satisfying
\[
 \prod_{v\in S}\prod_{j=1}^m
 \left(\frac{|L_{vj}(z)|_v}{\|z\|_v}\right)^{d_v}
 <\exp\bigl(-(m+\eta)h([z])\bigr)
\]
lie in a finite union of proper \(K\)-linear subspaces.
The case \(\Omega=k\) is classical. The full hypothesis
\(\ST(\Omega)\) of \cite{O} allows independent choices at the infinite
places and implies \(\ST_0(\Omega)\). In particular \(\ST(\PP)\) holds
by \cite{OAI,O}. No invariance of \(\Omega\) under conjugation enters
the single-place hypothesis.

Let \(n\) run through an infinite set \(\NN\) of positive integers in
increasing order. In the proof we freely restrict to further subsequences,
carrying all the data with us.

\begin{definition}\label{def:rep}
A number \(z\) is represented on \(\NN\) if one can fix \(K,S\) and
a finite list \(y_i(n)\in K\) of height \(O(n)\) so that for each
integer \(p\ge1\) there are finite sums
\begin{equation}\label{eq:rep}
 \left|z-\sum_i y_i(n)\sum_j c_{ij,p}(n)u_{ij,p}(n)\right|\le e^{-pn}
\end{equation}
for all sufficiently large \(n\in\NN\). Each \(c_{ij,p}(n)\) takes
values in a finite subset of \(K\), and each \(u_{ij,p}(n)\) is an
\(S\)-unit in \(K\) of height \(O_p(n)\). The inner lengths and
coefficient sets may depend on \(p\). The list of \(y_i\) must be
chosen before \(p\).
\end{definition}

Write \(B_{\NN}\) for the field generated by the represented numbers
over \(k\), and \(B\) for the full sequence of positive integers. Thus
\(B\subseteq B_{\NN}\). A variable target \(z(n)\) will also be allowed
in \eqref{eq:rep}. It then has size at most \(e^{O(n)}\), by taking a
single precision and using \(\delta\log^+|a|\le h(a)\) in \(K\).
For fixed \(K,S\) the variable targets form a ring. In a product,
expand two approximants, using extra precision to absorb exponential
growth, and use all pairwise products of the fixed lists. For a sum
concatenate the lists. All algebraic constants are represented after
a suitable field choice. For any finite tuple in \(B_{\NN}\), clearing
one fixed nonzero denominator gives represented numbers with common
\(K,S\), by taking a compositum and enlarging the allowed set of places.
We may always include all places over the rational primes below the
finite places in \(S\).

\begin{mainthm}[Moving coefficients]\label{thm:D}
Fix \(\NN\) and \(\Omega\) satisfying \(\ST_0(\Omega)\). Fix \(k\)-linearly independent
\(\kappa_1,\ldots,\kappa_p\in\Omega\), a tuple \(\vect C\) of distinct
labels of \(\vect C_*\), and finitely many \(\beta_l\in B_{\NN}\).
Fix a number field \(K_0\), \(D>0\), and a finite set of monomials,
for example all those of total degree at most a fixed \(d\ge0\).
There is an \(A>0\) such that for all sufficiently large \(n\in\NN\)
and all polynomials of the following form supported within this set
\[
 P_{j,n}(X)=\sum_\mu b_{j\mu}(n)X^\mu,\qquad
 b_{j\mu}(n)=\sum_l a_{j\mu l,n}\beta_l,\qquad
 a_{j\mu l,n}\in K_0,\quad h(a_{j\mu l,n})\le Dn,
\]
we have
\begin{equation}\label{eq:moving}
 \bigl(\exists j,\mu\quad |b_{j\mu}(n)|\ge e^{-Dn}\bigr)
 \quad\Longrightarrow\quad
 \left|\sum_j\kappa_jP_{j,n}(\vect C)\right|\ge e^{-An}.
\end{equation}
This holds also for the family of all moments and arbitrary indexed
orderings satisfying \(\mathrm{WR}\). The tuple \(\vect C\) may be empty.
\end{mainthm}

The threshold and \(A\) may depend on all the fixed data, including
\(\NN\). The lower bound on a coefficient is measured after the
\(\beta_l\) have been combined. A normalization is important because
\(B\) itself contains Liouville numbers.

\paragraph{Fixed coefficients.}
For any finite selection the estimate rules out an identity
\(\sum_j\kappa_jP_j(\vect C)=0\) over \(B_{\NN}\) with some nonzero
\(P_j\). Indeed, use their finitely many coefficients as \(\beta_l\)
and a fixed array of zeros and ones. Taking \(\kappa_1=1\) gives
independence over \(B_{\NN}\). Clearing denominators of rational
functions of the family shows that each \(k\)-independent tuple from
\(\Omega\) stays linearly independent over \(B_{\NN}\CC\), proving
linear disjointness. Taking for the \(\kappa_j\) distinct monomials
in a transcendence basis of \(\Omega/k\) proves joint independence of
that basis and the family over \(B_{\NN}\). Algebraic extension of the
base now gives independence of the family over \(\Omega B_{\NN}\).
Thus Theorem~\ref{thm:A} will follow from Theorem~\ref{thm:D}, the two
field inclusions and normality in Section~\ref{sec:comparison}.
The independence also makes \(x\mapsto C_b[x]\) injective for each \(b\).

\section{An estimate independent of the number of shifts}\label{sec:bound}

A failure of \eqref{eq:moving} would give an increasing subsequence and
a choice of coefficients at each step for which the polynomial evaluation
decays faster than \(e^{-An}\) for every fixed \(A\).
We develop an estimate for the finite sums that will detect such
cancellation. The number of terms may grow with the precision in
\eqref{eq:rep}.

\paragraph{Sequences.}
Fix a nonprincipal ultrafilter \(\FF\) on the indices of the chosen
subsequence. In Sections~\ref{sec:bound}--\ref{sec:transfer}, eventual
statements and limits in \(n\) are taken along \(\FF\), unless otherwise
specified. Finitely many eventual conditions hold simultaneously,
and a sequence in a finite set takes a single value eventually.
Write \(L\) for the field of \(K\)-valued sequences modulo equality
along \(\FF\). A nonzero class has a representative nonzero eventually,
so inversion is defined there. Use the analogous field of complex
sequences for numerical evaluations. Say that \(f\) has \emph{rate at least}
\(a\in\RR\) if \(|f(n)|\le e^{-tn}\) eventually for every \(t<a\).
Call \(f\) negligible if this holds for every \(a\). Rates add as lower
bounds for products, and the minimum is a lower bound for sums.

Let \(U\) consist of the nonzero classes in \(L\) having height \(O(n)\)
and eventually being \(S\)-units for some fixed \(S\) depending on the
class. A finite list has a common \(S\). The group
\(\Gamma=U/K^\times\), written additively, is torsion-free. Indeed a
sequence whose fixed positive power is constant takes only finitely many
values eventually. Choose representatives \(u_g\) for \(g\in\Gamma\).
The limit
\[
 w(g)=\lim_{\FF}\frac{-\log|u_g(n)|}{n}
\]
exists by boundedness, is independent of the representative and is
additive. The constants \(u_gu_h/u_{g+h}\in K^\times\) will be retained.

\begin{lemma}\label{lem:units}
The \(u_g\) are linearly independent over \(K\).
\end{lemma}
\begin{proof}
In a minimal dependence, absorb the nonzero coefficients into the
representatives and write one term as the sum of \(m\) independent
terms \(z_i\). The case \(m=1\) would identify two degrees. For \(m\ge2\),
take \(S\) large enough that all \(z_i\) and their sum are \(S\)-units.
The projective height of \(z\) tends to infinity along \(\FF\).
Otherwise bounded-height ratios in the fixed field \(K\) would be
constant along \(\FF\) by Northcott's theorem. At each \(v\in S\)
replace a coordinate form having maximal absolute value on \(z\)
by the sum of all coordinates. These choices are fixed along \(\FF\),
and each new system is invertible. The product formula for the units
gives the unnormalized product \(\exp(-h([z]))\), hence the normalized
product \(\exp(-(m+1)h([z]))\). Apply the classical Subspace Theorem
with \(\eta=1/2\), allowing these replacements at finite places too.
One of the finitely many proper subspaces must contain \(z\) along
\(\FF\), contrary to independence.
\end{proof}

Put \(R_0=K[U]\subset L\), \(R=\Frac R_0\). Lemma~\ref{lem:units}
gives a unique finite expansion of each element of \(R_0\) by degrees.
The coarser grading by \(w\) groups several possible degrees together.
The next estimate follows the method of \cite[Lemma~4.3]{Ch}.

\begin{lemma}\label{lem:bound}
Assume \(\ST_0(\Omega)\). Let \(E_1,\ldots,E_s\in L\) be linearly
independent over \(R\), with \(h(E_i(n))\le Hn\) eventually, \(H\ge0\).
For a finite sum
\[
 f=\sum_{i,g}c_{ig}E_i u_g,\qquad c_{ig}\in\Omega,
\]
collect the terms by \((i,g)\) and assume some coefficient is nonzero.
Put \(a=\min_{c_{ig}\ne0}w(g)\). Then
\begin{equation}\label{eq:bound}
\begin{aligned}
 &f\text{ has rate at least }a-H/\delta,\\
 &|f(n)|>e^{-tn}\text{ eventually for every }
 t>a+\big(1+s(s+1)\big)H/\delta .
\end{aligned}
\end{equation}
The losses in the exponents are independent of the support.
\end{lemma}
\begin{proof}
For the first bound use the triangle inequality and
\(\delta\log^+|E_i(n)|\le Hn\). For the other, order \(\Gamma\) by a
translation-invariant total order comparing weights first. Break ties
lexicographically using the finite basis expansions in
\(\Gamma\otimes\QQ\) with an ordered basis. This works by torsion-freeness.
Choose \(i_0\) attaining \(a\) and the least degree \(g_0\) with nonzero
coefficient in that row.

Let \(G\) be the finite set of degrees in the sum. For every \(q>1\)
there are nonempty finite \(A,B'\subset\Gamma\) with
\(A+G\subset B'\) and \(|B'|\le q|A|\). In fact the sets
\[
 B_t=\left\{\sum_{g\in G} l_g g:0\le l_g\le t,\ l_g\in\ZZ\right\}
\]
have cardinality at most \((t+1)^{|G|}\), so some two successive ones
have ratio at most \(q\). This includes the trivial group. For a fixed
such pair use the coordinates
\[
 z=(E_i u_h:1\le i\le s,\ h\in B'),\qquad m=s|B'|.
\]
These are independent over \(K\) in \(L\), first by independence over
\(R\) of the \(E_i\), then by Lemma~\ref{lem:units}. Enlarge \(S\) for
the finitely many units involved. For any fixed system allowed by
\(\ST_0(\Omega)\) and any \(\epsilon>0\), eventually
\begin{equation}\label{eq:st}
 \left(\prod_{v\in S}\prod_{j=1}^m |L_{vj}(z)|_v^{d_v}\right)
 \prod_{v\notin S}\|z\|_v^{m d_v}\ \ge\ e^{-\epsilon n}.
\end{equation}
Indeed \(h([z])\le Cn\) for some \(C\) depending on the pair of sets.
The product is the normalized product times \(e^{m h([z])}\).
Apply \(\ST_0(\Omega)\) with \(\eta=\epsilon/(1+C)\) and use independence
to avoid a finite union of proper subspaces. In dimension one the
normalized product is a fixed positive constant. In particular
\eqref{eq:st} excludes zero evaluations before logarithms are taken.

With coordinate forms throughout, the logarithm of this product is at
most \(s(s+1)|B'|Hn\). Over \(S\) each unit contributes zero and the
\(E_i\) contribute at most \(s|B'|Hn\) in total. Outside \(S\) the
logarithmic maximum summed with local weights is at most
\(\sum_i h(E_i)\), since the \(u_h\) are units there.

At \(v_0\) replace the coordinates \((i_0,h+g_0)\), \(h\in A\), by
\(u_h f\). These are fixed linear forms over \(\Omega\), with factors
\(u_hu_g/u_{h+g}\) in \(K^\times\). On the replaced columns the minor is
triangular with nonzero diagonal. Indeed a term off the diagonal in that
minor requires \(h'=h+g-g_0>h\). If \(f\) has rate at least \(r\), the
logarithmic change per replacement divided by \(n\) is at most
\(\delta(a-r)+H+o(1)\), using
\(-\delta\log|E_{i_0}|\le Hn\). By \eqref{eq:st}, letting \(\epsilon\)
decrease to zero at fixed \(A,B'\) gives
\[
 \delta(r-a)\le H+\frac{|B'|}{|A|}s(s+1)H .
\]
Now let \(q\) decrease to one. Failure of the strict inequality
in \eqref{eq:bound} at any larger \(t\) would give rate at least \(t\)
by the ultrafilter property.
\end{proof}

\paragraph{Finite sums with a weight variable.}
In the Hahn series field \(L((T^\RR))\), series have well-ordered
support. We use the subring \(\mathcal A\) of all series with
coefficients in \(R_0\). The series used for numerical comparison will
even have finite support below each real cutoff. Write \(r=\sum_a r_a\)
for the finite decomposition of \(r\in R_0\) by weights, and put
\(\widehat r=\sum_a r_aT^a\). This is an injective ring map, since
weights add under multiplication and the coefficients sum back to
\(r\). Call its image the finite regular expansions. For these expansions
we use numerical evaluation \(\widehat r\mapsto r\).

We also allow fractions of these finite expansions with a nonzero
homogeneous denominator \(dT^\rho\), where \(d\in R_0\) has weight
\(\rho\). They still have finite support and evaluation is summation
of coefficients in \(L\). By \eqref{eq:bound} with \(E_1=1,H=0\),
the denominator has rate exactly \(\rho\), in the sense of both bounds
there. Let \(Q_{ij}\) be such fractions and let the fixed
\(\kappa_j\in\Omega\) be \(K\)-independent. If some \(Q_{ij}\ne0\),
then \eqref{eq:bound} holds for
\[
 f=\sum_{i,j}E_i\kappa_j\,\operatorname{ev}(Q_{ij}),\qquad
 a=\min\bigcup_{i,j}\supp Q_{ij}.
\]
Indeed clear a common homogeneous denominator. At any degree with a nonzero
numerator coefficient, independence of the \(\kappa_j\) prevents cancellation
after collecting the coefficients for a given \(i\) and degree.
The shift by the weight of the denominator cancels on dividing back.
The constants still use \(s\) alone for the number of \(E_i\).
The threshold in each estimate can depend on the entire finite expansion.
We never evaluate an infinite Hahn series by summing its coefficients.

\section{The first pole in a block expansion}\label{sec:block}

\subsection{The two ends of a block}

We work with all the moments and any orderings satisfying \(\mathrm{WR}\).
Fix a label at base \(b\). For a moment let \(r\) be its exponent and
put \(\sigma=0\). For an ordering put \(r=1\) and take its given mask
\(\sigma\). Denote the corresponding constant by \(X\).
The number of digits through length \(j\) is
\[
 N_b(j)=\sum_{i=1}^j i(b^i-b^{i-1})
       =jb^j-\frac{b^j-1}{b-1}.
\]
At offset \(h=0,\ldots,b^{j+1}-b^j-1\) within the block of length \(j+1\)
the denominator is \(b^{N_b(j)+(h+1)(j+1)}\).
The numerator is \((b^j+h)^r\) in increasing order and
\(b^{j+1}-1-h\) in decreasing order.

Define rational functions recursively by
\[
 (Z-1)F_r(A,Z)=A^r+\sum_{i<r}\binom ri F_i(A,Z),\qquad
 G(A,Z)=\frac{A-1}{Z-1}-\frac{1}{(Z-1)^2}.
\]
Thus \(F_0=1/(Z-1)\). For the finite sums take \(A,Z\in\QQ\) with
\(Z\ne0,1\). Let \(H_r\) be the sum of \((A+h)^r/Z^{h+1}\)
over \(0\le h<l\).
Shifting the summation index and expanding \((A+h+1)^r\) gives
\[
 (Z-1)H_r=A^r-Z^{-l}(A+l)^r+\sum_{i<r}\binom ri H_i.
\]
Induction on \(r\) gives \(H_r=F_r(A,Z)-Z^{-l}F_r(A+l,Z)\).
Replacing the numerator by \(A-1-h\) gives \(G(A,Z)-Z^{-l}G(A-l,Z)\)
by telescoping \(ZG(A,Z)-G(A-1,Z)=A-1\).
For the initial and terminal contributions use
\[
\begin{array}{c|cc}
 e & P_e(Z)&Q_e(Z)\\ \hline
 0& F_r(Z,bZ)&F_r(Z,Z)\\
 1& G(bZ,bZ)&G(Z/b,Z)
\end{array}
\qquad J_{e,e'}(Z)=P_{e'}(Z)-Q_e(Z).
\]
In particular the whole block contributes
\(b^{-N_b(j)}P_{\sigma(j+1)}(b^j)
-b^{-N_b(j+1)}Q_{\sigma(j+1)}(b^{j+1})\).

For integer \(n\) let \(k_b=k_b(n)\) be maximal with \(k_b b^{k_b}\le n\)
and put \(Z_b=b^{k_b}\), \(U_{b,t}=b^{-N_b(k_b+t)}\) for \(t\ge0\).
For \(k_b\ge1\) take as prefix \(A_X\) the complete blocks of lengths
less than \(k_b\) plus
\(b^{-N_b(k_b-1)}P_{\sigma(k_b)}(b^{k_b-1})\).
Telescoping gives
\begin{equation}\label{eq:block}
 X=A_X+\sum_{t\ge0}U_{b,t}J_{\sigma(k_b+t),\sigma(k_b+t+1)}(b^t Z_b).
\end{equation}
Indeed, the prefix and the first \(t\) terms give all complete blocks
through length \(k_b+t\), plus
\(U_{b,t}Q_{\sigma(k_b+t)}(b^tZ_b)\).
The absolute contribution of length \(j+1\) is at most
\(b^{(j+1)(r+2)-N_b(j)}\). From \(j\ge r+2\) on these majorants
decrease by at least a factor of two, so a tail is bounded by twice
its first majorant. This also proves absolute convergence and justifies
\eqref{eq:block}, since the extra terminal term tends to zero.

The prefix is rational of height \(O(n)\). For the complete blocks use
the denominator \(b^{N_b(k_b-1)}\le b^n\) and the bounded sum of
absolute values. The correction has the same power of \(b\) and a
fixed rational function of \(b^{k_b-1}\). For each fixed \(t\), \(Z_b\)
and \(U_{b,t}\) belong to \(U\), with heights \(o(n)\) and \(O_t(n)\)
respectively, and either choice of end function at \(b^tZ_b\) has
height \(o(n)\). Consequently for every fixed \(t\) the error on
retaining the first \(t\) terms in \eqref{eq:block} is at most
\(|U_{b,t}|e^{o(n)}\), by the same tail estimate and the terminal term.

The inequalities defining \(k_b\) give
\(k_b\log b/\log n\to1\) and
\(\rho_b=\lim_{\FF}k_bZ_b/n\in[1/b,1]\).
Using the formula for \(N_b\) yields
\begin{equation}\label{eq:weight}
 \lambda_{b,t}=w([U_{b,t}])=b^t\rho_b\log b
             =\lim_{\FF}\frac{b^t Z_b\log n}{n}.
\end{equation}
Here \([\,\cdot\,]\) denotes degree in \(\Gamma\).
Each bit \(\sigma(k_b+t)\) has a fixed value \(e_{X,t}\) along \(\FF\).
Use the series
\begin{equation*}\tag{6a}\label{eq:series}
 S_X=\sum_{t\ge0}U_{b,t}
      J_{e_{X,t},e_{X,t+1}}(b^tZ_b)\,T^{\lambda_{b,t}}.
\end{equation*}
Each term is a finite fraction of the kind in Section~\ref{sec:bound}.
Indeed \(Z_b\) has weight zero, and all the end denominators are
homogeneous of weight zero. They are the reason that \(\mathcal A\)
was defined using \(R_0\) as its coefficient ring. If we allowed
the Hahn series in \(\mathcal A\) to have coefficients
in \(R\), the enlarged ring would already contain \(S_X\).

\subsection{Scaling the powers simultaneously}

Fix a base \(b\). For each fixed nonzero element of the ring \(W\)
defined below, we will show that \(b^{t+1}Z_b-1\) fails to divide it
in the corresponding ring \(V_t\) for all sufficiently large \(t\).
This will let us test the coefficients of a derivative for divisibility
even after inverting the other block denominators. The various \(Z_c\)
need not be multiplicatively independent. A linear map with one
intertwining property suffices.

\begin{lemma}\label{lem:scale}
There is a family of \(K\)-linear maps \(\Phi_y:R_0\to L\), indexed by
\(y\in L^\times\), such that \(\Phi_1(x)=x\) and
\(\Phi_y(Z_c x)=y Z_c\Phi_y(x)\) for every base \(c\).
For each fixed \(x\), the values \(\Phi_y(x)\) are given by a Laurent
polynomial in \(y\).
For fixed \(x\ne0\) there are only finitely many \(y\in L^\times\)
with \(\Phi_y(x)=0\).
\end{lemma}
\begin{proof}
For each \(g\in\Gamma\) put
\(\psi_g(n)=\log|u_g(n)|/\log n\).
Declare \(g,h\) equivalent if \(\psi_g-\psi_h\) tends along \(\FF\)
to an integer. Fix one representative in each class and let \(\phi(g)\)
be that integer relative to the representative of \(g\). Since
\(\log Z_c/\log n\to1\), we have
\(\phi(g+[Z_c])=\phi(g)+1\). Constant factors in products of the \(u_g\)
make no difference to the limit. On the basis in Lemma~\ref{lem:units}
put \(\Phi_y(u_g)=y^{\phi(g)}u_g\) and extend linearly.
This gives the required identities. A nonzero value at one gives the
finiteness assertion by clearing powers of \(y\). We use no additivity
of \(\phi\) on general pairs.
\end{proof}

Put \(p_t=b^{t+1}Z_b-1\),
\(Y_t=(b^{t+1}Z_b)^{-1}\), and \(\Psi_t=\Phi_{Y_t}\).
At this point allow a denominator \(0\ne d\in R_0\) if there is
\(c_d\in L^\times\) with
\[
                  \Psi_t(dx)=c_d\Psi_t(x)\qquad(x\in R_0).
\]
Such denominators are closed under multiplication. Let \(V_t\subset R\)
be the ring of fractions with these denominators. In particular
\(c^sZ_c-1\) is allowed when \(c^s Z_c\ne b^{t+1}Z_b\).
Let \(W\) be the subring generated by \(R_0\) and all
\((c^s Z_c-1)^{-1}\) for \(s\ge0\) and bases \(c\). Each \(x\in W\)
has a fixed denominator \(d\) allowed for every sufficiently large \(t\),
since the \(Y_t\) are distinct. For \(x\ne0\) we then have
\[
                   x\in V_t,\qquad x\notin p_t V_t
                   \quad\text{for all sufficiently large }t.
\]
In fact \(\Psi_t(dx)\ne0\) eventually by Lemma~\ref{lem:scale}. If
\(x=p_t y\) with \(y\in V_t\), use an allowed denominator \(e\) for \(y\).
Then \(\Psi_t(edx)=c_e\Psi_t(dx)\ne0\), whereas \(edx=p_t d(ey)\) is
killed by \(\Psi_t\). This argument uses only the displayed action of
allowed denominators.

\subsection{Which term can have the pole?}

\begin{lemma}\label{lem:first}
Fix \(c\le b\) and \(g\in\RR\). For all sufficiently large \(t\),
among the indices \(s\ge0\) with \(\lambda_{c,s}\le\lambda_{b,t}+g\),
we have \(c^s Z_c\ne b^{t+1}Z_b\). The equality
\(c^{s+1}Z_c=b^{t+1}Z_b\) is possible in this range only for \(c=b,\ s=t\).
\end{lemma}
\begin{proof}
By the last limit in \eqref{eq:weight} the two possible equalities,
respectively, imply
\begin{equation}\label{eq:collision}
 \lambda_{c,s}=b\lambda_{b,t}\qquad\text{or}\qquad
 c\lambda_{c,s}=b\lambda_{b,t}.
\end{equation}
For \(c<b\) both factors \(b\) and \(b/c\) exceed one.
Since \(\lambda_{b,t}\to\infty\), the bound excludes both for all \(s\)
at once. For \(c=b\) the first is excluded in the same way and the second
requires \(s=t\).
\end{proof}

Figure~\ref{fig:twofour} shows the distinction on the scales
\(n=2j4^j\). Here \(k_2=2j,\ k_4=j\), so \(Z_2=Z_4\).
The base-two term \(s=2t\) has the same weight as the base-four term \(t\).
Its two possible denominators, however, miss the pole of the initial
base-four contribution. A match requires \(s+e=2(t+1)\), \(e=0,1\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=2.55cm,y=1cm,font=\small]
 \draw[->] (0,0) -- (4.35,0) node[right] {weight};
 \foreach \x/\lab in {1/{\lambda},2/{2\lambda},4/{4\lambda}}{
  \draw[densely dotted] (\x,0) -- (\x,2.12);
  \node[below] at (\x,0) {$\lab$};
 }
 \node[anchor=east] at (.55,1.75) {base 4};
 \node[anchor=east] at (.55,.65) {base 2};
 \draw[thick,ink] (1,1.75) -- (2,.65);
 \draw[thick,dashed] (1,1.75) -- (4,.65);
 \fill[ink] (1,1.75) circle (2.4pt) node[above left] {$t$};
 \draw[fill=white,thick] (1,.65) circle (2.4pt) node[right] {$2t$};
 \fill[ink] (2,.65) circle (2.4pt) node[right] {$2t+1$};
 \fill (4,.65) circle (2.4pt) node[right] {$2t+2$};
\end{tikzpicture}
\caption{At \(n=2j4^j\), read down from the top point of weight
\(\lambda=\lambda_{4,t}\). The open circle has equal weight. The solid
and dashed segments show where the denominator \(4^{t+1}Z_4-1\)
first matches the initial and terminal denominators of the base-two
blocks, respectively.}
\label{fig:twofour}
\end{figure}

\begin{proposition}\label{prop:pole}
Under \(\mathrm{WR}\) the series \(S_X\) are algebraically independent
over \(\Frac\mathcal A\).
\end{proposition}
\begin{proof}
Clear denominators and choose a nonzero polynomial \(P\) over
\(\mathcal A\) of least total degree giving a relation. Keep only the
variables occurring in \(P\), indexed by \(i\), and write \(S_i\) for
their series. Each partial derivative is nonzero in characteristic zero,
so by minimality its value at \(S\) is nonzero. Choose the largest
base \(b\) among these variables and at that base the largest degree
\(r\), counting an ordering as degree one. For one such variable \(i_*\)
choose \(g\) so that
\[
 d_i=[T^g](\partial_i P)(S),\qquad d_{i_*}\ne0.
\]
All \(d_i\) lie in \(W\). Indeed each coefficient of the series \(S_i\)
lies there, and the Hahn product at a fixed weight is a finite sum.

Put \(\lambda=\lambda_{b,t}\). Let \(E_{i,t}\) be the coefficient of
the \(t\)-th term of \eqref{eq:series} at base \(b\), including \(U_{b,t}\),
and set \(E_{i,t}=0\) for other bases. By Lemma~\ref{lem:first},
for every fixed \(g'\) and all large \(t\), all coefficients of
\(S_i-T^\lambda E_{i,t}\) of weight \(\le\lambda+g'\) lie in \(V_t\).
The threshold works simultaneously for all weights in this range.
We claim the same for
\begin{equation}\label{eq:variation}
 P(S)-\Delta_t P,\qquad
 \Delta_t P=\sum_i T^\lambda E_{i,t}(\partial_i P)(S).
\end{equation}
This holds for coefficients and variables and is preserved under
addition. For products use the identity
\[
 (PQ)(S)-\Delta_t(PQ)
 =(P(S)-\Delta_t P)(Q(S)-\Delta_t Q)-(\Delta_t P)(\Delta_t Q).
\]
Each differential has support bounded below by \(\lambda\) plus a
fixed constant, so their product contributes nothing in the required
range for large \(t\). The two factors of the first product have fixed
lower bounds on their supports for large \(t\). Apply the induction
hypotheses with the lower bound of the other factor subtracted from
\(g'\). This handles negative weights in the coefficients.

Since \(P(S)=0\), taking weight \(\lambda+g\) gives
\(\sum_i E_{i,t} d_i\in V_t\) eventually. Divide by \(U_{b,t}\), a unit
of \(R_0\). For the initial end of a moment of degree \(r\), multiplication
by \(p_t^{r+1}\) leaves \(r!\) modulo \(p_tV_t\). Indeed by the
recurrence for \(F_r\) the only surviving term for \(r>0\) comes from
\(i=r-1\), giving \(r(r-1)!\), and the assertion starts with \(F_0\).
For a reversed block the degree is one and the coefficient is \(-1\)
by the formula for \(G\). The terminal end is regular by
Lemma~\ref{lem:first}. Thus
\begin{equation*}\tag{8a}\label{eq:principal}
       \sum_{\substack{i\text{ at base }b\\ r_i=r}} d_i\,c_{i,t}
                 \ \in\ p_tV_t
\end{equation*}
for all large \(t\), with \(c_{i,t}=r!\) for moments and
\(c_{i,t}=1-2e_{i,t+1}\) for orderings. Lower degrees disappear after
the multiplication, since the fixed \(d_i\) eventually belong to \(V_t\).

If \(r\ne1\), this is a fixed nonzero element of \(W\), a contradiction.
For \(r=1\), let \(d_{\mathrm{sum}}\) be the sum of the \(d_i\)
over all degree-one variables at base \(b\). The left side is
\(d_{\mathrm{sum}}-2\sum_i e_{i,t+1}d_i\), where the sum runs only
over the orderings at this base. The vector of these linear
coefficients is nonzero, even if the moment is absent. Every interval of
the prescribed length in the limiting rows has full rank. Indeed finitely
many bits are fixed simultaneously along \(\FF\), and \(k_b\to\infty\).
Full rank over \(\QQ\) persists over \(L\). Hence the expression is
nonzero for arbitrarily large \(t\), and one fixed nonzero value in \(W\)
recurs infinitely often since there are finitely many bit patterns.
This again contradicts the property of \(W\) following
Lemma~\ref{lem:scale}.
\end{proof}

\section{From formal independence to the lower bound}\label{sec:transfer}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
If the estimate fails for fixed data, choose successively larger \(n\)
and witnesses with evaluation less than \(e^{-ln}\) at step \(l\).
Clear one fixed nonzero denominator for the \(\beta_l\) and enlarge
\(K\) to include \(K_0\). The evaluation remains negligible and the
coefficient lower bound holds with a larger constant \(D\). The new
coefficients are variable targets of \eqref{eq:rep}, since the
\(a_{j\mu l,n}\) are themselves exact targets of height \(O(n)\).
Translate each polynomial by the vector of rational prefixes from
\eqref{eq:block}, writing its evaluation in terms of the tails
\(x_X=X-A_X\). The resulting coefficients, now denoted by \(b_{j\mu}\),
are again variable targets. It suffices to show they are all negligible.
In fact the inverse translation uses polynomials in the prefixes of
size \(e^{O(n)}\). It would make every original coefficient negligible,
contradicting the normalization on a fixed finite set of indices.

\paragraph{One denominator for all precisions.}
Collect the fixed lists \(y_i\) for all the \(b_{j\mu}\) in \(L\).
Choose an \(R\)-basis \(E_1,\ldots,E_s\) of their span from these
lists, so \(h(E_i(n))\le Hn\) eventually for a common \(H\).
Choose \(0\ne D_0\in R_0\) clearing the denominators of the basis
coordinates of all the \(y_i\). This one denominator need not be
homogeneous. Lemma~\ref{lem:bound} with \(E_1=1,H=0\) applied to \(D_0\)
gives size at most \(e^{O(n)}\) for both it and its inverse. After multiplication by \(D_0\) and an increase in
precision, \eqref{eq:rep} gives for every real \(p\)
\begin{equation}\label{eq:approx}
 D_0 b_{j\mu}-\sum_i E_i r^{(p)}_{ij\mu}
    \text{ has rate at least }p,\qquad r^{(p)}_{ij\mu}\in R_0 .
\end{equation}
Here finite-valued coefficients are constant along \(\FF\). If \(s=0\)
this already proves negligibility.

\paragraph{Stabilization.}
Put \(C_0=(1+s(s+1))H/\delta\). Subtract two approximations
\eqref{eq:approx} of precision at least \(p\).
Lemma~\ref{lem:bound} shows that every difference of their finite
regular expansions vanishes below weight \(p-C_0\). Indeed a surviving
weight \(a<p-C_0\) in any row would put the rate strictly below \(p\).
Consequently there are \(B_{ij\mu}\in\mathcal A\) agreeing with
\(\widehat r^{(p)}_{ij\mu}\) below \(p-C_0\). Define each coefficient
by its stable value. Below each cutoff the resulting support is finite
because it agrees there with a single finite expansion. In particular
it is well ordered and all coefficients belong to \(R_0\).

\paragraph{Using the same finite approximation twice.}
For a fixed list \(\alpha_i\) of numerical sequences, say a vector
of series \(B_i\) represents a numerical \(y\) in these rows if \(y\)
has some finite rate lower bound and for every real \(M\) there are
finite fractions \(Q_i\) as in Section~\ref{sec:bound} such that
\[
 Q_i=B_i\text{ below }M,\qquad
 y-\sum_i\alpha_i\operatorname{ev}(Q_i)
       \text{ has rate at least }M.
\]
The same \(Q_i\) must serve both purposes. We have just obtained this
property for \(D_0 b_{j\mu}\) with rows \(E_i\), using \(p\ge M+C_0\).
The tail \(x_X\) has the property with one row \(1\) and series \(S_X\).
Take the terms preceding a weight \(\lambda_{b,t}\ge M\) and use the
error estimate after \eqref{eq:block}.

The property is additive in fixed rows and is preserved on multiplying
by such a one-row expansion. To check multiplication, let \(u\le0\)
bound below both the numerical rates and all the formal supports of
the two factors. Use precision \(p\ge\max(u,M-u)\). Then the numerical
approximants also have rate at least \(u\), and the finite expansions
have no weights below \(u\). Subtracting the products one factor at
a time gives numerical error of rate at least \(p+u\), and every
formal error has support in weights \(\ge p+u\). Thus negative
weights cause no loss of the desired precision.

Apply these rules to the polynomial evaluations, placing the \(j\)-th
summand in the columns indexed by \(j\). In rows \(E_i\kappa_j\), the
negligible numerical expression \(D_0\sum_j\kappa_j\sum_\mu b_{j\mu}x^\mu\)
is represented by
\begin{equation}\label{eq:formal}
                 \left(\sum_\mu B_{ij\mu} S^\mu\right)_{i,j}.
\end{equation}
Every entry vanishes. Otherwise fix a nonzero coefficient at a weight
\(a\) and use precision \(M>a+C_0\). The numerical sum of the finite
approximations has rate at least \(M\). Their least weight is at most
\(a\), contradicting the fraction form of \eqref{eq:bound}, since the
\(\kappa_j\) are independent over \(K\).

By Proposition~\ref{prop:pole} every \(B_{ij\mu}\) vanishes. In
\eqref{eq:approx} we may therefore use finite approximants with no
weights below an arbitrary \(M\), and numerical error of rate at least
\(M\). The first bound in \eqref{eq:bound} gives rate at least
\(M-H/\delta\) for \(D_0b_{j\mu}\). Each \(b_{j\mu}\) is negligible,
as claimed. The case of no variables uses only the constant coefficient
in \eqref{eq:formal}.
\end{proof}

\section{The two coefficient fields and normality}\label{sec:comparison}

\subsection{One low-complexity length in a long prefix}\label{sec:digits}

We give the decomposition in detail because the positions selected
within a word may depend on the scale while the list of heights must
work at every precision. See \cite[Lemma~2.1 and Section~2.2]{Ch},
where the walk and short-return method is credited to Lyapunov Weaver,
and \cite[Section~3.1]{TH}. Fix a finite alphabet in \(k\), a word \(w\)
on it and \(0<|\alpha|<1\) with \(\alpha\in k\). Suppose that on
\(\NN\) there are \(M_n/n\to\infty\) with
\(p_{w[0,M_n)}(n)\le cn\). We prove that \(\sum_{i\ge0}w_i\alpha^i\)
is represented on \(\NN\).

At scale \(n\) pad the given prefix by zeros forever. Its complexity
\(p\) has \(p(n)\le(c+1)n\), counting the crossing factors and the
zero word. By summing increments, some \(\lfloor n/2\rfloor\le l<n\)
has \(p(l+1)-p(l)\le 2(c+1)\). Mark the initial \(l\)-word, the zero
word and all \(l\)-words with at least two right extensions. Each
\(l\)-word has an extension, so there are at most \(2(c+1)+2\) marked
words. Mark every position starting one.

Consecutive marks have distance at most \(p(l)+1\). A longer unmarked
interval repeats a window with deterministic continuation, yielding an
unmarked cycle, impossible because of the zero tail. The segment from
one mark up to the next is determined by the first marked word and
the letter following that window. Those data fix the next window and
then the continuation until the next mark. Thus these segments have
a bounded number of types and length \(O_c(n)\).

Put \(L=\lfloor n/4\rfloor\), so \(2L\le l\). Starting at zero, go
to the last subsequent mark within distance \(L\) if one exists.
Otherwise go to the next mark. Two successive steps have total length
greater than \(L\), since otherwise the earlier short step did not
reach the last eligible mark. Thus \(8r\) steps reach at least \(rn\)
and at most \(8r(c+3)n\) for each positive integer \(r\). The choices
before stopping do not depend on \(r\). Long steps already have a
bounded number of types.

For a finite word \(u\) write \(V(u)=\sum_{i<|u|}u_i\alpha^i\).
For a short step between marked words \(u,v\), the possible distances
belong to \(I=\{1\le d\le L:u[d,l)=v[0,l-d)\}\). We claim that two
weights suffice for all such distances,
\begin{equation}\label{eq:overlap}
          V(u[0,d))=A_{uv}+\alpha^d B_{uv}\qquad(d\in I).
\end{equation}
For empty or singleton \(I\) take \(B_{uv}=0\) and choose \(A_{uv}\)
directly. Otherwise put \(d_0=\min I\) and \(W=u[d_0,l)\). Each
positive difference \(e=d-d_0\) is a period of \(W\) by overlap.
For any two such differences \(e,f\), we have \(e+f\le |W|\).
Reading the first \(e+f\) letters with the two periods shows that the
prefixes of lengths \(e,f\) commute under concatenation. Their values
therefore give one common quotient
\(R'=V(W[0,e))/(1-\alpha^e)\) for every positive difference.
Take \(A_{uv}=V(u[0,d_0))+\alpha^{d_0}R'\) and \(B_{uv}=-R'\).

All these weights and the values of the long segments lie in a fixed
number field. Horner evaluation gives height \(O(n)\) for the word
values, and division by \(1-\alpha^e\) preserves this order. List them
in a bounded number of slots, padding with zeros. A short step from
\(a\) to \(a'\) contributes
\(\alpha^a A_{uv}+\alpha^{a'} B_{uv}\). A long step uses its value
times \(\alpha^a\). For precision \(p\) choose \(r\) with
\(-r\log|\alpha|>p\) and read \(8r\) steps. For large \(n\) the endpoint
lies inside the given prefix. The geometric tail is then at most
\(e^{-pn}\). All shifts are powers of \(\alpha\) of exponent \(O_p(n)\)
and hence units outside a fixed finite set of places. Finite choices
of slots can be made by coefficients zero and one. This proves
\eqref{eq:rep}, and in particular \(\DD\subseteq B\) by taking
\(M_n=n^2\) on all scales.

\subsection{Mahler values at possibly singular arguments}\label{sec:mahler}

We use values \(f(\alpha)\) with \(\alpha\in k,\ |\alpha|<1\).
We require \(f\) analytic at zero and at \(\alpha\), all Taylor
coefficients at zero in \(k\), and an equation
\[
 D(z) f(z)=\sum_{i=1}^s P_i(z) f(z^{q^i}),
 \qquad q\ge2,\quad D,P_i\in k[z],\quad D\ne0
\]
on a punctured neighborhood of every point of the open disc.
Here \(q\) is an integer. The equation need not hold at a pole.
This convention includes the usual finite values obtained from formal
Mahler series over \(k\). We use the known convergence near zero and
meromorphic continuation of those series
\cite[Section~3.1.2]{ABS}. For a meromorphic continuation the identity
near zero gives the punctured identities throughout the disc by the
identity theorem.

All Taylor coefficients lie in a common number field. Indeed write
\(l=\ord_0 D\). Comparing coefficients of degree \(m+l\) determines the
\(m\)-th coefficient from earlier ones as soon as \((m+l)/q<m\).
Only the polynomial coefficients and finitely many initial coefficients
are needed. If \(\alpha=0\), the value itself lies in \(k\).

For \(\alpha\ne0\), we explain the passage through singularities,
following \cite[Lemma~3.1]{Wa} and \cite[Section~5]{Lo}.
Write \(V(z)=(f(z),\ldots,f(z^{q^s}))^\top\) and
\(V(z)=M(z)V(z^q)\), where \(M\) has first row
\((P_1/D,\ldots,P_s/D,0)\) and ones just below the diagonal, with
all other entries zero. This includes \(s=0\).
Choose \(a\) so large that \(\gamma=\alpha^{q^a}\) lies in a disc
about zero on which \(V\) is analytic and \(D\) has no zeros off the
origin. On a punctured neighborhood of \(\alpha\), iterate \(a\) times
with denominators cleared to obtain
\[
                 d(z)f(z)=C(z)V(z^{q^a})
\]
with polynomial \(d\ne0\) and polynomial row \(C\), both over \(k\).
Power maps send sufficiently small punctured neighborhoods into
punctured neighborhoods of the next points. Thus the iteration is valid
even if intermediate iterates are poles. Both sides now extend
analytically to \(\alpha\).

Put \(r=\ord_\alpha d\). For each component \(j\) it suffices to
represent the jet values \(V_j^{(i)}(\gamma)\), \(0\le i\le r\).
Indeed, the numbers represented on all integer scales form a subring
of \(\Cplx\) containing \(k\), by Section~\ref{sec:scales}.
Once the jet values belong to this subring, so does the derivative of
order \(r\) of the right side at \(\alpha\), by the product and chain
rules. On the left the derivative is \(d^{(r)}(\alpha)f(\alpha)\),
so we can recover \(f(\alpha)\) in the subring by multiplying by
\(1/d^{(r)}(\alpha)\in k\).

Adjoin the first derivatives of the current components to the system
and repeat for a total of \(r\) steps. The resulting column \(U\)
contains the required derivatives, with \(U=V\) when \(r=0\).
Differentiation gives \(U(z)=M_*(z)U(z^q)\) on the small punctured
disc. Each step squares the common denominator, so the entries of
\(M_*\) are rational over \(k\) and regular there. Only forward products are
needed, so a singular companion matrix causes no difficulty.

Choose \(t\) with \(q^t\le n<q^{t+1}\) and set \(\gamma_j=\gamma^{q^j}\).
For each coordinate \(i\), with \(e_i\) the corresponding unit vector,
\[
 U_i(\gamma)=y_i(n)U(\gamma_t),\qquad
 y_i(n)=e_i^\top M_*(\gamma_0)\cdots M_*(\gamma_{t-1}).
\]
Enlarge the common number field for \(f\) to contain \(\gamma\) and the
coefficients of \(M_*\). This fixes a field containing all \(\gamma_j\),
all entries of the matrices and rows, and all Taylor coefficients of
\(U\) at zero.
Fix also a finite set of places outside which \(\gamma\) is a unit.
Multiplication by a matrix increases the affine height of a row
by at most the affine height of the matrix plus the logarithm of the
inner dimension, by the local maximum inequalities. The fixed rational
functions at \(\gamma_j\) have heights \(O(1+q^j)\). Summing gives
affine height \(O(q^t)\) for \(y_i(n)\), so its entries are exact
variable targets of height \(O(n)\) in Section~\ref{sec:scales}.

For any prescribed precision \(p\), approximate each component of
\(U(\gamma_t)\) by its Taylor polynomial of degree \(J\) at zero.
Choose \(J\) with \(|\gamma|^{J+1}\le e^{-q(p+1)}\).
Since \(q^t>n/q\), the error \(O_J(|\gamma|^{(J+1)q^t})\) is
at most \(e^{-pn}\) for large \(n\). The powers \(\gamma_t^j\), \(0\le j\le J\), are
unit shifts of height \(O_p(n)\), with the single fixed sequence
\(1\) in \eqref{eq:rep}. The product and sum rules of Section~\ref{sec:scales}
absorb the growth of the row entries by using extra precision.
Thus each \(U_i(\gamma)\) is represented. The subring argument gives
a representation of \(f(\alpha)\), proving \(\MM\subseteq B\).

\subsection{Logarithmically many changes}\label{sec:errors}

Suppose that at arbitrarily large lengths \(M\) a word \(w\) differs
in at most \(c'\log M\) positions from a reference word \(v_M\) of length
\(M\) satisfying \(p_{v_M}(j)\le cj\) for \(1\le j\le M\).
Its value as in Section~\ref{sec:digits} is represented on some
\(\NN\). A finite tuple with common \(M\) admits the same \(\NN\),
even with different arguments and alphabets. We can map letters of
each reference word outside the corresponding alphabet into it, which
increases neither complexity nor distance.

For the scale selection we use the dyadic maximization of
\cite[Lemma~5]{TH}. Let \(H=\lfloor\log_2 M\rfloor\) and let \(F(k)\)
count positions below \(2^k\) in the union of the error sets. For some
fixed positive integer \(D\) we have \(F(H)\le DH\).
Maximize \(F(k)-4Dk\) over \(\lfloor H/4\rfloor\le k\le H\) at \(h\).
Comparison with the left endpoint gives \(h\le H/2\).
Comparison with \(h+j\) gives
\[
             F(h+j)-F(h)\le4Dj\qquad(0\le j\le h).
\]
Thus \(n=2^h\to\infty,\ M/n\to\infty\), and there are only \(O_L(1)\)
changes in \([n,Ln)\) for each fixed \(L\). Extract increasing \(n\).

Apply the construction of Section~\ref{sec:digits} at scale \(n\) to
the reference prefixes. Store the correction below \(n\) as a single
additional weight of height \(O(n)\). Up to the selected endpoint
the remaining corrections are boundedly many powers of the argument
with coefficients in a fixed finite set. Beyond the endpoint use the
geometric estimate for the actual word. The same list of weights works
at every precision, as required.

\subsection{Normality and examples}\label{sec:normal}

Fix a radix \(b\), a word \(u\) of length \(h>0\), and put \(p=b^{-h}\).
For a word \(v\) of length \(j\), let \(S(v)\) be the sum over wholly
contained length-\(h\) windows of their indicators of equality with \(u\),
each centered by subtracting \(p\). Summing over all \(b^j\) possible
words gives
\[
                  \sum_v S(v)^2\le j(2h+1)b^j .
\]
Indeed the sum of products for disjoint windows vanishes by summing
over the letters of just one window. The other products have modulus
at most one and there are at most \(2h+1\) possibly overlapping starts
for each start. For any \(m\) distinct words of length \(j\ge1\) this
gives
\[
        \sum_{\rm selected}|S(v)|
        \le\epsilon jm+\frac{2h+1}{\epsilon}b^j\qquad(\epsilon>0)
\]
by \(\epsilon j|S|\le(\epsilon j)^2+S^2\).

In a concatenation, allow any \(b^j-b^{j-1}\) distinct words of
length \(j\) in each successive block, even allowing leading zeros.
Count the occurrences of \(u\) among the first \(M\) starting positions.
When \(N_b(j-1)\le M<N_b(j)\), the completed words have total
discrepancy at most \(\epsilon M+O_{b,h,\epsilon}(b^j)\), including
at most \(h\) extra starts per word at boundaries. A partial word costs
at most \(j\). Since \(N_b(j-1)\ge (j-2)b^{j-1}\), division by \(M\)
and then \(\epsilon\downarrow0\) give frequency \(b^{-h}\).

In particular every permutation of the integers within each length
works. The radix expansion of the resulting value is the prescribed
word. Indeed summing the place values inside each slot gives its integer
times the reciprocal power for the end of the slot. The expansion has
infinitely many digits different from \(b-1\), since each complete
block contains distinct words and its size tends to infinity. Thus the
canonical expansion agrees. This proves the normality assertion and
completes Theorem~\ref{thm:A}.

The curve-period field contains \(\pi\), transcendental over \(k\)
by \cite{OAI,O}. Taking its powers as the \(\kappa_j\) in
Theorem~\ref{thm:D} gives joint independence of \(\pi,\vect C_*\) over
\(B\). For a concrete enlargement of the tuple put
\(\Lambda=\sum_{j\ge1}10^{-j!}\). Its factorial truncations with
denominator \(10^{j!}\) and error at most \(2\cdot10^{-(j+1)!}\)
give a Liouville number. It belongs to \(B\). Store the digits through
position \(n\) as one weight. Up to any fixed multiple of \(n\), there
is at most one further factorial position for all sufficiently large
\(n\), since successive ratios tend to infinity. The corresponding
power of ten is a unit shift, and the tail beyond the multiple can
be made smaller than \(e^{-pn}\). Thus
\[
                        \pi,\ \Lambda,\ C_2,\ C_4,\ C_{10}
\]
are algebraically independent over \(k\). In fact one may add any one
element of \(B\) transcendental over \(k\) to \(\pi,\vect C_*\) in this
way. See also \cite[Theorem~1.1]{Kr} for lacunary series over curve periods.

\section{Algebraic descent and digit consequences}\label{sec:descent}

\paragraph{Intersection on a common sequence.}
Let \(\Omega\) satisfy \(\ST_0(\Omega)\). For any \(\NN\) and
\(k\subseteq B_0\subseteq B_{\NN}\) we have
\begin{equation}\label{eq:intersection}
       \ac{\Omega B_0\CC}\ \cap\ \ac{B_{\NN}}=\ac{B_0}.
\end{equation}
Indeed take a transcendence basis of \(\Omega/k\) and adjoin to it
the members of \(\vect C_*\), forming a family \(Z\). By the fixed
coefficient argument after Theorem~\ref{thm:D}, \(Z\) is independent
over \(B_{\NN}\). An element \(x\) of the intersection is algebraic
over \(B_0(Z)\). If \(x\) were transcendental over \(B_0\), the
independence of \(Z\) over \(\ac{B_{\NN}}\), hence over \(B_0(x)\),
would make \(x,Z\) independent over \(B_0\). This contradicts its
algebraicity. The other inclusion is immediate.

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Use \(B_0\subseteq B\), so \eqref{eq:intersection} excludes membership
of \(x\) in \(B_{\NN}\) for every \(\NN\). If the first conclusion
fails, let \(L\) tend to infinity and choose strictly increasing bad
lengths \(n\) with \(M_n=Ln\). Section~\ref{sec:digits} with \(\alpha\)
the reciprocal radix puts \(x\) in \(B_{\NN}\) after multiplication
by \(\alpha\) and addition of the integer part. Failure of the second
conclusion gives a fixed bound \(c'\log M\) on the distance for
arbitrarily large \(M\), since a constant reference word always exists
and the minimum is attained. Apply Section~\ref{sec:errors} instead.

For \(C_b\) we may take \(\Omega=k\), \(B_0=\DD\MM\), using
Theorem~\ref{thm:A}. For \(\sqrt{\pi+C_b}\) take \(\Omega=\PP\)
with the same \(B_0\). The radicand is positive. Algebraicity of the
square root over \(B_0\) would make \(C_b\) algebraic over \(\PP B_0\),
again impossible.
\end{proof}

\begin{corollary}\label{cor:liminf}
If the fractional digit word \(w\) of an irrational real \(\xi\)
in one integer base satisfies \(\liminf_n p_w(n)/n<\infty\),
then \(\xi\) is transcendental over \(\Omega\CC\). The family
\(\vect C_*\) remains algebraically independent over \(\Omega B(\xi)\),
and \(\Omega\) and \(B(\xi)\CC\) are linearly disjoint over \(k\).
The latter two assertions also hold for a tuple with common good lengths,
with no independence required within the tuple.
\end{corollary}
\begin{proof}
Use the good lengths as \(\NN\), so \(p_w(n)\le Cn\) there. By
Section~\ref{sec:digits}, \(\xi\in B_{\NN}\), with the same argument
working for each member of the tuple on common lengths. This proves
the independence assertions. By \eqref{eq:intersection} with \(B_0=k\),
it remains to exclude algebraicity of \(\xi\) over \(k\).

We give a direct proof of the instance of \cite[Theorem~1]{AB}
used here.
Write \(y\) for the fractional part and \(b\) for the radix.
For each sufficiently large good length \(n\), two equal windows of
length \(n\) start among positions \(0,\ldots,Cn\) (take \(C\) integral).
Let \(i\) be the first start and \(d>0\) their distance.
Put \(q=\lfloor n/2\rfloor\). For the least \(t\ge1\) with \(td\ge q\)
there are equal \(q\)-windows at \(i\) and \(j=i+td\), since
\((t-1)d+q\le n\) permits each successive comparison. Thus
\(i+q\le j\le (3C+1)q\). Subtracting the two prefix integers gives
an integer \(p\) with
\[
             |y b^j-y b^i-p|\le b^{-q},\qquad |p|\le b^j.
\]
If \(y\) were algebraic, use the Subspace Theorem over \(\QQ\) with
the forms \(X,Y,yX-yY-Z\) at infinity and coordinate forms at primes
dividing \(b\). For \((b^j,b^i,p)\) the product before normalization
is at most \(b^{-q}\) and the projective height at most \(j\log b\).
The vector is integral and has maximum norm one at every other prime.
Taking \(\eta<1/(3C+1)\) positive gives a fixed nonzero rational relation
\(A b^j+B b^i+D p=0\) infinitely often. But then
\[
                 |A+Dy|b^q\le |Dy-B|+|D|,
\]
so \(A+Dy=0\). Irrationality gives \(A=D=0\), hence also \(B=0\).
\end{proof}

\paragraph{The Thue--Morse example.}
Let \(t_j\) be the parity of the binary digit sum of \(j\), and
\(\theta=\sum_{j\ge0}t_j2^{-j-1}\).
Since \(t_{2j}=t_j,\ t_{2j+1}=1-t_j\), there are just two possible
aligned words of each dyadic length. A length-\(n\) factor fits in
two adjacent aligned words of the smallest dyadic length at least \(n\).
The two words and the starting offset give at most \(8n\) possibilities.
An eventual period \(p>0\) would imply \(t_{2^m-p}=t_{2^m}=1\) for
all large \(m\). Yet the binary digit sum of \(2^m-p\) is \(m\) minus
the digit sum of \(p-1\), so its parity alternates. This excludes
rationality, since the fractional tails of a rational expansion have
a common bounded denominator and are eventually periodic.
The sign series \(f(z)=\sum_j(-1)^{t_j}z^j\) satisfies
\(f(z)=(1-z)f(z^2)\), with \(\theta=1/2-f(1/2)/4\).
Thus \(\theta\in\DD\cap\MM\), and by the corollary and
Section~\ref{sec:normal}, \(\theta,\pi,C_2,C_4\) are algebraically
independent over \(k\).

\paragraph{Why the scales must be common.}
For an arbitrary fractional digit word in a fixed base, assign alternate
intervals \([L_i,L_{i+1})\), \(L_i=(i+1)!\), to two words and fill their
other positions with zeros. Put the initial digit in just one word.
The two values sum to the original number without carries.
Each word has infinitely many zero intervals of the indicated form.
At \(n=L_i,\ M=L_{i+1}\) for such an interval it has at most \(n+1\)
factors of length \(n\) in the prefix, and \(M/n\to\infty\).
Each value thus lies in some \(B_{\NN}\). A field allowing unrelated
subsequences contains every real number by adding these values and
an integer. This example uses finite prefixes.

\paragraph{Descent for \(U\)-numbers.}
We prove Theorem~\ref{thm:B} in a slightly stronger form. Allow
\(B_0\subseteq B_{\NN}\) when consecutive scales in \(\NN\) eventually
have bounded ratios. Throughout \(B_0\) contains \(k\).
\begin{proof}
Use the family \(Z\) from \eqref{eq:intersection}. Then \(x\) is
transcendental over \(B_0\) and algebraic over \(B_0(Z)\).
Theorem~\ref{thm:D} gives the moving bound also for a polynomial in
finitely many variables from \(Z\), with no extra left scalars.
Indeed group monomials by their exponents in the transcendence basis
of \(\Omega/k\). The corresponding monomials in that basis give
\(k\)-independent \(\kappa_j\). Distinct original monomials have
distinct pairs of exponent vectors, so the coefficient normalization
is preserved.

Select finitely many of the parameters, denoted by \(z\), giving a
nonzero relation
\[
 F(z,x)=0,\qquad F(Y,T)=\sum_\mu p_\mu(T)Y^\mu,\qquad
 p_\mu\in B_0[T].
\]
Such a relation follows by clearing denominators. Choose the maximum
\(m\) of the \(T\)-degrees as small as possible. By independence of \(z\),
\(m>0\) and \(F(z,T)\) has degree \(m\).
There is no complex \(\alpha\) with \(F(Y,\alpha)\) identically zero.
Otherwise \(\alpha\) is algebraic over \(B_0\) and its minimal polynomial
divides all \(p_\mu\). It does not vanish at \(x\). Dividing gives a
relation of smaller maximum degree.

Fix \(d\). For \(c=(c_0,\ldots,c_d)\in\Cplx^{d+1}\) let
\(g_c(T)=\sum_{i=0}^d c_iT^i\). Form the Sylvester determinant
\[
                R(Y,c)=\operatorname{Res}_{T;m,d}(F(Y,T),g_c(T))
\]
with fixed slots \(m,d\), a polynomial in \(Y,c\) over \(B_0\).
For every \(c\ne0\) it is nonzero as a polynomial in \(Y\).
Choose \(y\) avoiding the vanishing of the leading \(T\)-coefficient
of \(F\) and of the finitely many polynomials \(F(Y,\alpha)\)
for roots \(\alpha\) of \(g_c\). This is possible over \(\Cplx\)
by the preceding paragraph. The product formula for the determinant
at \(y\) is, up to sign, the leading coefficient of \(F(y,T)\) to
the \(d\)-th power times the product of \(g_c\) over its \(m\) roots
with multiplicity. It stays nonzero even if the second degree drops,
including a nonzero constant \(g_c\). On the compact set
\(\max_i|c_i|=1\), the maximum absolute value of the \(Y\)-coefficients
of \(R\) thus has a uniform positive lower bound.

For \(0\ne Q\in\ZZ[T]\) of degree at most \(d\), take \(H=H(Q)\)
and \(g_c=Q/H\). Each \(c_i\) is rational of height at most \(2\log H\).
Hence the \(Y\)-coefficients of \(R\) are linear combinations of fixed
elements of \(B_0\) with rational coefficients of height \(O_d(\log H)\),
using the fixed finite monomials in \(c\). Whenever \(\log H\le n\in\NN\)
and \(n\) is sufficiently large, the moving estimate gives
\[
         e^{-An}\le |R(z,c)|\ll |g_c(x)|\le |Q(x)|.
\]
The upper bound uses the same root product for \(F(z,T)\), taking
one copy of \(x\) and bounding all other evaluations uniformly on the
compact set. The implicit constant is absorbed by increasing \(A\).
If successive ratios are eventually at most \(R_*>0\), choose the first
scale \(n\ge\log H\) for large \(H\). Then \(n\le R_*\log H\), so
\(w_d(x)\le A R_*\). This proves both the bounded-ratio version and the
theorem on all integral scales.
\end{proof}

\section{Exact exponents and a second separation result}\label{sec:old}

Here we use the approximation field \(E\) of \cite[Definition~2.2]{O}.
We recall the order of its quantifiers. For a tuple of targets, fix
a Galois number field, allowed places, a number of variables \(y\),
a degree bound \(D\) in \(y\), and \(C>0\). For each \(0<\sigma\le1\)
and \(A\ge1\) there is a finite list of tuples of rational expressions
\(G_i(y,z)/D_0(y,z)\) with numerator and denominator degrees in \(y\)
at most \(D\). The number of auxiliary variables \(z\) and their degree
bounds may depend on \(\sigma,A\). For each sufficiently large integer
\(N\) choose one tuple and values in the field with nonzero denominator,
error at most \(e^{-AN}\), and \(h(y_i)\le C\sigma N\).
Each auxiliary sequence consists eventually of units outside the allowed
places of height \(O_{\sigma,A}(N)\) or has height \(o(N)\). The field
\(E\) consists of the admissible single targets.

\begin{proposition}\label{prop:inclusion}
We have \(B\CC\subseteq E\) and \(\trdeg_B E=2^{\aleph_0}\).
The inclusion holds also with the ordering labels replaced by arbitrary
masks, without a rank assumption.
\end{proposition}
\begin{proof}
For \eqref{eq:rep} on all scales take \(n=\lfloor\sigma N\rfloor\)
and choose \(p\) with \(p\sigma/2>A\). The fixed \(y_i(n)\) are
the small variables. Each finite-valued coefficient is of height
\(o(N)\), and each unit is an allowed auxiliary variable. Enlarge to
a Galois closure and enlarge the allowed places once. A single polynomial
of degree one in the small variables and at most two in the auxiliaries
suffices.

For a block constant use the same rescaling and precision.
By \(k_b b^{k_b}\le n<(k_b+1)b^{k_b+1}\) and the formula for \(N_b\),
the lower limit on all scales of \(N_b(k_b+t)\log b/n\) is at least
\(b^{t-1}\log b\). Choose \(t\) making this greater than \(p+1\).
Retaining the first \(t\) terms of \eqref{eq:block} suffices, by its
tail estimate. Use the prefix and one as small variables. For each
retained term take \(U_{b,s}\) and the actual value of the rational
function \(J\) as auxiliaries. The latter has height \(o(n)\), uniformly
over the finitely many bit choices. Thus these constants lie in \(E\).
Field closure gives the inclusions. At one fixed base
Theorem~\ref{thm:D} gives an independent family over \(B\) of cardinality
continuum. The reverse bound follows from \(E\subseteq\Cplx\).
\end{proof}

Assume henceforth in this section the full \(\ST(\Omega)\) of \cite{O}.
Write \(B'=B\CC\). By \cite[Theorem~5.2]{O}, \(\Omega\) and \(E\)
are linearly disjoint over \(k\). Consequently \((\Omega B')\cap E=B'\).
Indeed express an element of the intersection as a quotient of two
\(B'\)-linear combinations of the same \(k\)-independent elements of
\(\Omega\), with nonzero denominator. Independence over \(E\) identifies
the quotient with a ratio of corresponding coefficients in \(B'\).

\begin{corollary}\label{cor:exact}
For every real \(x\in\Omega B'\setminus B'\), \(w_d(x)=d\) for each
\(d\ge1\). The multiplicative bound of \cite[Corollary~8.1]{O} holds
for the remainder matrices at \(x\), including additive real shifts
over \(E\).
\end{corollary}
\begin{proof}
The intersection identity places \(x\) in \(\Omega E\setminus E\).
Apply \cite[Corollaries~8.1 and 8.2]{O}.
\end{proof}

Explicitly let \(X_{ij}\), \(0\le i<n,\ 0\le j<m\), be the coefficient
of \(Z^i\) in the remainder of \(Z^{n+j}\) modulo \((Z-x)^n\), plus
an arbitrary fixed entry of \(E\cap\RR\). Take \(Y\in(\Omega E\cap\RR)^{n\times l}\)
and \(a\in(\Omega E\cap\RR)^n\).
For a finite set \(S\) of primes denote by \(|v|_{S'}\) the product,
over the nonzero entries of an integer vector, of their absolute
values with all prime factors in \(S\) removed.
For \(0<\tau\le1,\ \epsilon>0\) and integer vectors \(q,h,p\) of lengths
\(m,l,n\) with \(Q=\|q\|_\infty\) sufficiently large and
\(\|h\|_\infty\le Q^{1-\tau}\), the bound is
\[
        |q|_{S'}|h|_{S'}|p|_{S'}
        \prod_{i=0}^{n-1}|(Xq+Yh+a-p)_i|\ \ge\ Q^{n-\epsilon}.
\]
For \(\Omega=\PP\) the corollary applies to \(x=\pi+\xi\) with any
real \(\xi\in B'\), since \(\pi\notin E\) by \cite{O}.
In particular it applies to all real elements of \(\DD\MM\CC\) added
to \(\pi\), including each \(C_b\).

\begin{proposition}\label{prop:oldscale}
For every \(\NN\), \(\Omega\) and \(E B_{\NN}\) are linearly disjoint
over \(k\). Both conclusions of Theorem~\ref{thm:C} hold for all real
\(x\in\ac{\Omega E}\setminus\ac E\).
\end{proposition}
\begin{proof}
Use the same approximation condition as for \(E\), now at
\(N=\lceil n/\sigma\rceil,\ n\in\NN\). For each \(\sigma\) these
indices tend to infinity. This condition includes the original \(E\)
and the generators of \(B_{\NN}\), using
\(\sigma N/2\le n\le\sigma N\) eventually and \(p\sigma/2>A\) as before.
It is closed under joint formation of finite tuples and fixed rational
expressions defined at the target. Indeed, take the common Galois
closure, concatenate the small variables, and combine the rational
functions by the indicated operations. After clearing denominators
the degree in the small variables has a bound fixed before \(\sigma,A\).
Use precision \(A+1\) on the inputs. Near the limiting tuple the
denominators of the fixed operations stay away from zero, so the
errors have size \(O(e^{-(A+1)N})\).

Suppose \(\sum_i\omega_i u_i=0\) with the \(\omega_i\in\Omega\)
independent over \(k\) and \(u_i\in E B_{\NN}\) not all zero. Fix
the field, places, number of small variables, degree bound and \(C\)
for this tuple. The scalar estimate of \cite[Lemma~5.1]{O} with
\(\theta=1\) supplies \(\eta>0\) before the auxiliary variables and
polynomials have been chosen. Use \(\sigma=\min(1,\eta/C)\) and \(A=2\).
On a subsequence one fixed polynomial tuple is used, and
\(h(y_j)\le\eta N\). The normalized formal sum has nonzero limit
\(\sum_i\omega_i\otimes u_i\) over \(k\), by independence. Yet
\[
      \left|\sum_i\omega_i G_i\right|
       \le |D_0|e^{-2N}\sum_i|\omega_i|\le |D_0|e^{-N}
\]
eventually, contradicting that scalar estimate with normalizer \(D_0\).
This proves disjointness.

Failure of either digit conclusion would put \(x\) in some \(B_{\NN}\).
If \(x\) is algebraic over \(\Omega E\), clearing denominators gives
\(\sum_i\omega_i P_i(x)=0\) with \(P_i\in E[T]\) not all zero and
the \(\omega_i\) independent over \(k\). Disjointness forces every
\(P_i(x)=0\), giving \(x\in\ac E\).
\end{proof}
The constants \(C_b\) belong to \(E\), so
Proposition~\ref{prop:oldscale} alone gives no digit bound for \(C_b\).
Theorem~\ref{thm:C} applies to them through the smaller field \(B_0\).

\section{A sharp criterion for reversing blocks}\label{sec:criterion}

For each base take any indexed collection of masks and include every
moment. Distinct labels may carry identical masks. In the condition
\(\mathrm{WR}\) we select only mask labels. For each finite selection
of \(h\ge0\) distinct mask labels at one base there is an \(L\ge1\)
such that, for all sufficiently large \(a\),
\begin{equation}\label{eq:rank}
 \operatorname{span}_{\QQ}
 \{(1,\sigma_1(j),\ldots,\sigma_h(j)): a\le j<a+L\}
 =\QQ^{h+1}.
\end{equation}
There is no condition between bases.

\begin{mainthm}\label{thm:E}
For this labelled family the following are equivalent.
\begin{enumerate}
\item Condition \eqref{eq:rank} holds at every base and for every
finite selection.
\item The moving estimate \eqref{eq:moving} holds for this family
with all the choices of data in Theorem~\ref{thm:D}, on every infinite
sequence of scales and for every \(\Omega\) satisfying \(\ST_0(\Omega)\).
\item For each finite tuple of distinct labels \(\vect z\) and each
\(d\ge1\), there are \(c,A>0\) such that every nonzero integer
polynomial \(P\) of total degree at most \(d\) satisfies
\[
                    |P(\vect z)|\ge cH(P)^{-A}.
\]
\item Every rational linear combination of a finite tuple of distinct
labels with coefficients not all zero is irrational and is not a
Liouville number.
\end{enumerate}
If \eqref{eq:rank} fails, a witness to failure of part~4 uses only
the affected masks and the two moments \(C_{b,0},C_{b,1}\) at that base.
\end{mainthm}
\begin{proof}
The implication \(1\Rightarrow2\) was proved in
Sections~\ref{sec:block}--\ref{sec:transfer}. For \(2\Rightarrow3\),
take \(\Omega=k\), the scalar and comparison tuples both \((1)\),
\(D=1\), and all integer scales. Use \(n=n_0+\lceil\log H(P)\rceil\)
with \(n_0\) past the threshold. Integer coefficients have logarithmic
height at most \(\log H(P)\), and some coefficient has modulus at least
one. Absorb the fixed shift and rounding into \(c\).
For \(3\Rightarrow4\) a rational value would give a linear relation after
clearing denominators. Approximating the linear combination by rationals
\(p/q\) with bounded \(|p/q|\) gives, after clearing its fixed rational
coefficients, a nonzero integer linear polynomial of height \(O(q)\)
and value a fixed multiple of \(q\) times the approximation error.
Part~3 excludes approximations of arbitrarily high order.

Suppose \eqref{eq:rank} fails. There are intervals \([a,a+L)\) with
both \(a,L\to\infty\) on which the rows span a proper subspace. Only
finitely many sets of binary rows are possible, so on a subsequence
there is a single nonzero integer vector \((c_0,c_1,\ldots,c_h)\)
annihilating all rows in the intervals. Some \(c_i\) with \(i>0\)
is nonzero. Put \(f(j)=c_0+\sum_i c_i\sigma_i(j)\) and let
\(D_{b,j}\) be the change in the value from reversing length \(j\)
alone, including its place value.

For the constant mask \(\vect1\) the two integers occupying a given
slot of the original and reversed lists sum to \(b^{j-1}+b^j-1\).
Thus
\begin{equation}\label{eq:complement}
 C_b(\vect1)+C_b=1+b^{-1}+b^{-1}C_{b,0}.
\end{equation}
Indeed the block contribution is \(b^{-N_b(j-1)}-b^{-N_b(j)}\)
times
\[
 \frac{b^{j-1}+b^j-1}{b^j-1}=1+b^{-1}+\frac{1}{b(b^j-1)}.
\]
The constant terms telescope and the last term yields the indicated
zeroth moment. Consequently
\begin{equation}\label{eq:variationnumber}
 \begin{aligned}
 Z&=\sum_{j\ge1} f(j)D_{b,j}\\
  &=c_0(1+b^{-1}+b^{-1}C_{b,0}-2C_b)
       +\sum_{i=1}^h c_i(C_b(\sigma_i)-C_b).
 \end{aligned}
\end{equation}
Apart from a rational constant this is a nontrivial linear combination
of the specified labels.

For completeness, with \(l=b^j-b^{j-1}\) we have
\[
 \frac{D_{b,j}}{b^{-N_b(j-1)}}=
 \sum_{r=0}^{l-1}(l-1-2r)b^{-j(r+1)}.
\]
The absolute value of each numerator is at most \(b^j-1\).
The geometric sum therefore gives
\(|D_{b,j}|\le b^{-N_b(j-1)}-b^{-N_b(j)}\).
In the displayed sum the initial term is \(1-b^{-1}-b^{-j}\)
and the remaining terms have total modulus at most \(b^{-j}\).
Thus the ratio tends to \(1-b^{-1}>0\).

If \(f\) vanishes eventually, \(Z\) is rational. Otherwise truncate
just before one of the intervals. The denominator divides
\(q=b^{N_b(a-1)}\), and the error is at most
\(C b^{-N_b(a+L-1)}\) for \(C\ge\sup_j|f(j)|\). For all sufficiently
late truncations the error is nonzero. At the first subsequent
nonvanishing index \(j\) the integer multiplier has modulus at least
one, and the contribution dominates the entire later tail of size at
most \(C b^{-N_b(j)}\), by the limit just proved.
Since \(N_b(i+1)\ge2N_b(i)\), the errors are smaller than \(q^{-A}\)
for any fixed \(A\) along sufficiently long intervals. Hence \(Z\)
is Liouville. Subtracting the rational constant preserves either
alternative, contradicting part~4. This proves \(4\Rightarrow1\).
\end{proof}

With at most one extra mask per base, \eqref{eq:rank} says that both
choices must occur with bounded gaps on a tail at every base carrying
a mask. As an example, reversing exactly the lengths that are squares
gives a Liouville difference from \(C_b\). Indeed the squares are
infinite and have unbounded gaps, so the truncation argument applies
with their indicator for \(f\). Both numbers are normal in base \(b\).

\section*{Formalization}

The accompanying \href{https://github.com/ixixi/champernowne-independence}{Lean 4
development} is identified by the manuscript version \texttt{c04}.
The file \texttt{checks/Claims.tsv} links the results, intermediate
steps and examples to declarations. The entry point
\texttt{checks/Verify.lean} imports \texttt{Champernowne} and reports
the types and axioms of the public declarations. The development uses
Lean 4.35.0 with the dependency revisions in \texttt{lake-manifest.json}.

For \(\Omega=k\) the mathematical arguments require only the classical
number-field Subspace Theorem as a subspace input. In Lean the available
projective theorem of \cite{OAI} supplies even those classical cases
by specialization, including the coordinate replacements in
Lemma~\ref{lem:units}. The curve-period consequences use the larger
coefficient field explicitly. The analytic definition in
Section~\ref{sec:mahler} is the input for the Mahler-value inclusion.
The proof represents each jet coordinate separately and recovers the
value in the subring of represented numbers. Lean also derives the
punctured identities from a convergent germ, a meromorphic continuation
and a local equation. Convergence near zero and the existence of the
continuation for formal Mahler series are cited from \cite{ABS}.
For \cite{O} in Section~\ref{sec:old}, Lean uses \href{https://github.com/ixixi/relative-subspace-approximation/tree/a3d8ac123c83fcae49d7524f7ec7c246ab777c5d}{OrbitProof at \texttt{a3d8ac123c83}}.


\begin{thebibliography}{OAI}
\setlength{\itemsep}{3pt plus 1pt minus 1pt}
\bibitem[AB]{AB}
B.~Adamczewski and Y.~Bugeaud,
\href{https://annals.math.princeton.edu/2007/165-2/p04}{On the complexity
of algebraic numbers I. Expansions in integer bases},
\emph{Ann. of Math.} \textbf{165} (2007), 547--565.
\href{https://arxiv.org/abs/math/0511674v1}{Preprint version,
arXiv:math/0511674v1} (2005).

\bibitem[AB2]{AB2}
B.~Adamczewski and Y.~Bugeaud,
\href{https://doi.org/10.1112/plms/pdp054}{Mesures de transcendance et
aspects quantitatifs de la méthode de Thue--Siegel--Roth--Schmidt},
\emph{Proc. Lond. Math. Soc.} (3) \textbf{101} (2010), 1--26.
The numbering refers to
\href{https://irma.math.unistra.fr/~bugeaud/travaux/MesTransDef1.pdf}{Bugeaud's
author manuscript}.

\bibitem[ABS]{ABS}
B.~Adamczewski, J.~P.~Bell and D.~Smertnig,
\href{https://doi.org/10.4171/JEMS/1244}{A height gap theorem for
coefficients of Mahler functions}, \emph{J. Eur. Math. Soc.}
\textbf{25} (2023), 2525--2571.

\bibitem[Ch]{Ch}
S.~Chen, \href{https://hexagonmath.org/2612.03991v1}{Complexity of
algebraic-base expansions, algebraic independence, and Mahler's \(3/2\)
problem}, preprint, Hexagon 2612.03991v1 (2026).

\bibitem[Kr]{Kr}
S.~Krisman, \href{https://hexagonmath.org/2612.01588v1}{Lacunary series
are transcendental over the field of curve periods}, preprint,
Hexagon 2612.01588v1 (2026).

\bibitem[Lo]{Lo}
C.~D.~Long, \href{https://hexagonmath.org/2612.05973v1}{Linear
disjointness of \(E\)-values and Mahler values}, preprint,
Hexagon 2612.05973v1 (2026).

\bibitem[Ma]{Ma}
K.~Mahler, \href{https://doi.org/10.4171/DMS/8/26}{Über die
Dezimalbruchentwicklung gewisser Irrationalzahlen}, \emph{Mathematica B
(Zutphen)} \textbf{6} (1937), 22--36. Reprinted in the collected
volume (2019), 459--474.

\bibitem[O]{O}
Y.~Odagiri, \href{https://hexagonmath.org/abs/2612.12916v1}{A relative
subspace theorem and sharp multiplicative approximation with sparse
perturbations}, preprint, Hexagon 2612.12916v1 (2026).

\bibitem[OAI]{OAI}
OpenAI, \href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/lean/OAI/NumberTheory/Transcendence/CurvePeriods/PolynomialApproximation.lean}{Curve-period projective Subspace Theorem},
Lean development of the projective theorem for systems of forms over the field of curve periods, revision \texttt{0364b3e06d1c}.

\bibitem[ST]{ST}
J.-H.~Evertse and R.~G.~Ferretti,
\href{https://arxiv.org/abs/1008.2340}{A further improvement of the
quantitative Subspace Theorem}, arXiv:1008.2340.

\bibitem[TH]{TH}
twinheterodox, \href{https://hexagonmath.org/2612.06146v1}{Curve periods
and low-complexity digit expansions}, preprint, Hexagon 2612.06146v1 (2026).

\bibitem[Wa]{Wa}
D.~Wachs, \href{https://hexagonmath.org/2612.03574v1}{Transcendental
Mahler values are \(S\)-numbers}, preprint, Hexagon 2612.03574v1 (2026).
\end{thebibliography}
\end{document}